\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\cond}{cond}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\repository}{https://github.com/planicrand/erdos-straus-depth-lean}

\hypersetup{pdftitle={A one-quarter exponent for Type II witness moduli in the Erdos-Straus equation},
pdfauthor={Teruaki Murakami}}
\title{A one-quarter exponent for Type II witness moduli\\
in the Erd\H{o}s--Straus equation}
\author{Teruaki Murakami}
\date{December 9, 2026 \quad (expanded revision)}

\begin{document}
\maketitle
\begin{abstract}
Assume the generalized Riemann hypothesis for Dirichlet \(L\)-functions.
For every \(0<\alpha<1/4\), there exist \(\eps,C>0\) with
\((4+\eps)\alpha<1\) such that, for all sufficiently large \(X\),
at least \(X\exp(-C(\log X)^{(4+\eps)\alpha})\) primes
\(p\in(X/2,X]\) with \(p\equiv1\pmod{840}\) have no Type II witness modulus
up to \(\lfloor\exp((\log X)^\alpha)\rfloor\). The previous weighted CRT
bound on the same progression reached \(1/5\). The improvement comes
from choosing the small-prime part of the CRT class by a simultaneous
high-moment bound. An lcm kernel accounts for the correlations, and a
coefficient-uniform affine Rankin estimate controls the regular part
of the resulting divisor sum. The argument retains the earlier
weighted Fourier transfer. The theorem, including the arithmetic
bounds and the finite CRT construction, has been checked in Lean 4.
\end{abstract}

\section{Statement and scope}

The Erd\H{o}s--Straus conjecture asks whether \(4/n\) is a sum of three
positive unit fractions for every integer \(n\ge 2\). For a prime \(p\)
we call \(R\) a \emph{Type II witness modulus} if there are positive
integers \(a,t\) with
\begin{equation}\label{eq:witness}
 R\equiv3\pmod4,\qquad at\mid (R+1)/4,\qquad R\mid pt+a .
\end{equation}
This is Dahan's divisor \(s\) in \cite[Theorem~3.9(ii)]{dahan1}, with his
pair \((u,a)\) corresponding to \((a,t)\) here. The cutoff is on this
divisor, not on a denominator shift or the time used by a search algorithm.

Let \(E_{840}(X,B)\) count primes \(p\in(X/2,X]\) with
\(p\equiv1\pmod{840}\) for which no \(R\le B\) satisfies
\eqref{eq:witness}, and put \(B_\alpha(X)=\lfloor\exp((\log X)^\alpha)\rfloor\).

\begin{theorem}\label{thm:main}
Assume Dirichlet GRH. For each \(0<\alpha<1/4\), there exist
\(0<\eps\le1\), \(C>0\), and \(X_0\) with \((4+\eps)\alpha<1\)
such that for every integer \(X\ge X_0\),
\[
 E_{840}(X,B_\alpha(X))\ \ge\
 X\exp\!\left(-C(\log X)^{(4+\eps)\alpha}\right).
\]
\end{theorem}

The same numerical lower bound for the unrestricted prime set follows by
inclusion. The theorem does not include the endpoint \(\alpha=1/4\),
assert optimality, exclude larger witnesses, or resolve the conjecture.

Dahan gives a logarithmic witness-modulus lower bound along an infinite
sequence of primes \cite[Theorem~9.7(a)]{dahan2}. Relative to the preceding
weighted CRT paper \cite{weighted}, the present result improves both
the admissible range \(\alpha<1/5\) and the loss exponent
\((5+\eps)\alpha\), with the same witness and the same progression.
The Fourier and prime-distribution steps are inherited. The quantitative
change is in the arithmetic production of a surviving CRT class:
its total weight is \(O((1+\log B)^{3+\eps})\) even though every free
coordinate has small load. In the notation of the weighted transfer, the
input exponent drops from \(K=4+\eps\) to \(K=3+\eps\), and the transfer
condition changes from \((5+\eps)\alpha<1\) to \((4+\eps)\alpha<1\). The argument below proves this for the Type II
family; it does not assert a quarter exponent for arbitrary forbidden
systems.

The proof has three stages. First, Sections~\ref{sec:fixing}--\ref{sec:moments}
reduce the fixed-class selection to deterministic divisor sums. Second,
the affine mean (Theorem~\ref{thm:affine}) supplies the estimate for
the regular moduli; Section~\ref{sec:params} combines it with the
other ranges. Finally, the previously established weighted Fourier
transfer is applied to the resulting CRT class. The proof of the
affine mean and its use below are written out independently of Lean.

\section{Fixing the small prime powers}\label{sec:fixing}

Put \(L=1+\log B\) and \(\mathcal M=\lcm(1,\dots,B)\). For
\(q\le B\) prime, write \(q^{b_q}\parallel\mathcal M\).
For \(y\ge7\), set
\[
 M=\prod_{q\le y}q^{b_q},\qquad N=\mathcal M/M,
 \qquad R=s_R r_R,\qquad
 s_R=\prod_{\substack{q\mid R\\q\le y}}q^{v_q(R)}.
\]
Only \(q\le B\) occur in the first product, and \(s_R\mid M,\ r_R\mid N\).
Assume \(B\ge840\). Sample \(z\) uniformly from the nonempty set of units
modulo \(M\) which are \(1\bmod840\) and are nonzero squares modulo each odd
prime dividing \(M\). This set contains \(1\). CRT identifies the free
fiber over \(z\) with the uniform independent product of the unit groups
modulo \(q^{b_q}\) for \(q>y\).

Let \(W_R^{\mathrm{ES}}\) consist of the classes \(-at^{-1}\bmod R\)
specified by \eqref{eq:witness}; it is empty unless \(R\equiv3\pmod4\).
The inverses exist since \(t\mid(R+1)/4\). For completeness, put
$d=at$. Then $R\equiv-1\bmod4d$ and $(d,R)=1$.
Write $d=2^j d_0$ with $d_0$ odd. If $j>0$, then $R\equiv-1\bmod8$,
so $(2/R)=1$. Quadratic reciprocity and $R\equiv3\bmod4$ give
\[
 (d_0/R)=(-1)^{(d_0-1)/2}(R/d_0)
        =(-1)^{(d_0-1)/2}(-1/d_0)=1.
\]
The case $d_0=1$ is included. Multiplying the class $u=-at^{-1}$
by the unit square $t^2$ does not change its Jacobi symbol.
Since $ut^2=-at=-d\bmod R$, we have $(u/R)=(-1/R)(d/R)=-1$.
This is the Jacobi obstruction of \cite[Theorem~2.4(b)]{dahan2}. Also
\(|W_{4m-1}^{\mathrm{ES}}|\le\tau_3(m)\), where \(\tau_3\) counts ordered
factorizations into three positive factors. Use \(W_R=W_R^{\mathrm{ES}}\)
except at \(R=840\), where all classes other than \(1\) are forbidden.
This extra modulus implements the progression; it need not obey the
Jacobi restriction.

With a fixed \(1<c\le3\), write
\[
 a(r)=\frac{c^{\omega(r)}}{\varphi(r)},\qquad
 x_R(z)=a(r_R)\,\#\{u\in W_R:u\equiv z\bmod s_R\},\qquad
 b_R=a(r_R)|W_R|.
\]
The bad event for \(R\) in the free fiber is exactly membership in the
image modulo \(r_R\) of the compatible forbidden classes, tested on free
units. Reduction of units from \(N\) to \(r_R\) is surjective with equal
fibers, so its probability is at most \(c^{-\omega(r_R)}x_R(z)\).
It depends only on the coordinates indexed by primes dividing \(r_R\).
If \(r_R=1\), there is no compatible original forbidden class, since the
fixed squares would give Jacobi symbol \(+1\). At \(R=840\), compatibility
forces the class \(1\). Thus empty-support events have zero weight.

Write \(I_q=\{2\le R\le B:q\mid r_R\}\) for a free prime and
\(I_1=\{2,\dots,B\}\). The total weight and the load at \(q\) are
\(\sum_{R\in I_1}x_R(z)\) and \(\sum_{R\in I_q}x_R(z)\), respectively.
We seek a single \(z\) for which the total is at most \(H\) and every load
is at most \(\lambda=\min(1/4,\log c/2)\). A sufficient condition is
\begin{equation}\label{eq:momentbudget}
 \E_z\sum_{R\in I_1}x_R(z)\le H/4,\qquad
 \sum_{q\ {\rm free}}\E_z
 \left(\lambda^{-1}\sum_{R\in I_q}x_R(z)\right)^k\le 1/4 .
\end{equation}
The mean of the sum of the normalized total and normalized \(k\)-th
powers is at most \(1/2\), so some \(z\) has a sum less than one.
Nonnegativity bounds each term individually.

For this \(z\), two events are neighbors when they share a free prime.
Every nonzero \(x_R\) is at most \(\lambda\), and the sum of neighboring
weights is at most \(\lambda\omega(r_R)\). The product of
\(1-x_{R'}\) over the neighbors is at least
\(\exp(-2\lambda\omega(r_R))\ge c^{-\omega(r_R)}\).
The asymmetric local lemma therefore gives avoidance probability at
least \(\prod_R(1-x_R)\ge e^{-2H}\). We use the weaker \(e^{-4H}\)
in the transfer, matching the formal estimate.

\section{The deterministic moment bound}\label{sec:moments}

For \(d\mid M\) and any residue \(v\bmod d\), the probability that
\(z\equiv v\bmod d\) is at most \(K(d)=840\,2^{\omega(d)}/\varphi(d)\).
Before the condition \(1\bmod840\), only primes dividing \(d\) affect
this probability; each odd square-unit restriction costs at most two
relative to uniform units modulo the corresponding prime power.
The condition \(1\bmod840\) costs at most \(\varphi(840)\le840\):
on the four relevant local factors the fixed residue is already a
square unit at the odd primes, so it is at least as probable under
the square restriction as in the full unit group.

Expand a \(j\)-th moment of the total over an arbitrary
\(I\subseteq\{2,\dots,B\}\). Each tuple of compatible-class tests
specifies a system of congruences with moduli \(s_{R_1},\dots,s_{R_j}\).
It is either inconsistent or one class modulo their lcm. The probability
bound thus applies to the tuple, without independence assumptions on
these tests. Allowing each tuple in the sum for every \(d\mid M\) divisible
by its lcm gives
\begin{equation}\label{eq:moment}
 \E_z\left(\sum_{R\in I}x_R(z)\right)^j
 \ \le\ {\cal D}_j(I):=
 \sum_{d\mid M}K(d)
       \left(\sum_{\substack{R\in I\\ s_R\mid d}} b_R\right)^j .
\end{equation}
More explicitly, for each $R$ expand the compatible-class count as a sum
of indicators $\ind_{z\equiv w\ (s_R)}$, indexed by $w\in W_R$.
In the $j$th power one sums over ordered tuples $(R_1,\ldots,R_j)$,
including repetitions, and over one class choice for each tuple entry.
If two integers solve all the chosen congruences, their difference
is divisible by every $s_{R_i}$ and hence by their lcm. Conversely,
adding a multiple of the lcm to any solution gives another solution.
Thus a consistent tuple is one class modulo $d_0=\lcm_i s_{R_i}$;
an inconsistent tuple has zero expectation. The mass of the
consistent class is at most $K(d_0)$.
In the right side of \eqref{eq:moment}, the term $d=d_0$ already
accounts for this upper bound: the expanded product of the $b_{R_i}$
counts every choice of $w_i$, with multiplier $\prod_i a(r_{R_i})$.
Additional divisors $d$ can only increase the sum.

For each fixed \(j\ge0\), a finite Euler product gives a bound
\[
 \sum_{d\mid M}K(d)\tau(d)^j\le F_j(y),\qquad
 F_j(y)\ll_j(1+\log y)^{O_j(1)}.
\]
Indeed the local nonconstant terms at \(p\le y\) sum to \(O_j(1/p)\),
uniformly in the exponent in \(M\). The weak Mertens product bound then
suffices. Also,
\begin{equation}\label{eq:marginal}
 \sum_{\substack{d\mid M\\s\mid d}}K(d)\tau(d)^j
 \ \le\ F_j(y)\frac{4^{\omega(s)}\tau(s)^j}{s}.
\end{equation}
To see this, write \(d=sh\); use submultiplicativity of
\(2^{\omega(d)}\tau(d)^j/\varphi(d)\) and
\(s/\varphi(s)\le2^{\omega(s)}\), then sum over \(h\mid M\).
We use \(F_j\) with the fixed factor \(840\) included only once.

If \(\sum_{R\in I:s_R=s}b_R\le U\) for every \(s\), the cover in
\eqref{eq:moment} is at most \(\tau(d)U\), giving
\({\cal D}_j(I)\le F_j(y)U^j\). If only
\(\sum_{R\in I:s_R=s} a(r_R)\le V\) is known, weighted Jensen followed by
\eqref{eq:marginal} gives
\begin{align}
 {\cal D}_j(I)&\le F_{j-1}(y)V^{j-1}J_j(I), \label{eq:crude}\\
 J_j(I)&=\sum_{R\in I}
 \frac{4^{\omega(s_R)}\tau(s_R)^{j-1}}{s_R}\,
 a(r_R)|W_R|^j,\qquad j\ge1. \notag
\end{align}
For clarity, the weighted Jensen step in \eqref{eq:crude} takes
the following form. Put $I(d)=\{R\in I:s_R\mid d\}$ and
$A_d=\sum_{R\in I(d)}a(r_R)$. Grouping by $s_R$ gives
$A_d\le\tau(d)V$. If $A_d=0$, the corresponding cover sum vanishes.
Otherwise apply convexity of $x\mapsto x^j$ with the weights
$a(r_R)/A_d$ to the values $|W_R|$:
\[
 \left(\sum_{R\in I(d)}b_R\right)^j
 \le A_d^{j-1}\sum_{R\in I(d)}a(r_R)|W_R|^j
 \le V^{j-1}\tau(d)^{j-1}
       \sum_{R\in I(d)}a(r_R)|W_R|^j .
\]
Multiply by $K(d)$ and sum over $d\mid M$. After interchanging
the two sums, the multiplier of $a(r_R)|W_R|^j$ is bounded
by $V^{j-1}$ times \eqref{eq:marginal} with $s=s_R$ and order
$j-1$. This gives exactly the stated $J_j(I)$.

The distinction between the envelope bound \(U\) and the base bound
\(V\) is responsible for retaining one more power of \(1/q\) in the
regular region.

\section{Arithmetic estimates in the four regions}

\subsection{Crude estimates and an exceptional tail}

We use the elementary divisor bounds
\[
 \sum_{n\le T}\frac{\tau(n)^m}{n}\ll_m (1+\log T)^{O_m(1)},
 \qquad a(qn)\le\frac6q\,\frac{\tau(n)^4}{n}\quad (q=1\text{ or prime}).
\]
The first follows from the same Euler-product argument, since
\(n\le T\) divides \(\lcm(1,\dots,T)\).
For the second, use submultiplicativity of
\(f_c(n)=c^{\omega(n)}n/\varphi(n)\), the bound
\(f_c(n)\le\tau(n)^4\), and \(c/(q-1)\le6/q\) for prime \(q\).
At fixed \(s_R=s\), the map \(R=sqn\mapsto n\) is injective.
Consequently \(V\) in \eqref{eq:crude}, on \(I_q\cap[2,T]\), is
\(q^{-1}(1+\log T)^{O(1)}\).

For \(G_j(R)=\tau(R)^{j+5}|W_R|^j\), the summand of \(J_j\) is at
most \(G_j(R)/R\). For every fixed integer \(\ell\ge1\),
\begin{equation}\label{eq:coarse}
 \sum_{2\le R\le T}\frac{G_j(R)^\ell}{R}
 \ll_{j,\ell} (1+\log T)^{O_{j,\ell}(1)}.
\end{equation}
In fact \(|W_R|\le841\tau(\lfloor(R+1)/4\rfloor)^2\) for \(R\ge3\)
and \(W_2=\varnothing\). Separate the two divisor factors by
Cauchy--Schwarz, and use the first harmonic estimate above for each
factor. The shifted factor costs at most four because each
\(\lfloor(R+1)/4\rfloor\) has at most four preimages and is at most \(R\).

For the exceptional set \(s_R>S\), take \(0<u\le1/2\) with
\(u\log y\le1\). Rankin's trick gives
\[
 \sum_{\substack{d\mid M\\d>S}}\frac1d
 \le S^{-u}\prod_{p\le y}\bigl(1-1/p\bigr)^{-12}
 \ll S^{-u}(1+\log y)^{12}.
\]
For the local inequality, \(p^{u-1}\le e/p\) and \(p^{u-1}<3/4\),
so the local geometric sum is at most \(1+12/p\).
Summing over \(R=s_Rr_R\) yields a bound of
\(O(L S^{-u}(1+\log y)^{12})\) for the harmonic mass of this set.
Together with \eqref{eq:coarse} for \(\ell=2\), Cauchy--Schwarz
gives an exceptional saving in \(J_j\) and hence in \({\cal D}_j\).

\section{The coefficient-uniform affine estimate}\label{sec:affine}
We give the proof in detail because uniformity in the affine coefficients is
essential: one coefficient below will be $h=s_Rq$, which is not fixed as
$B$ increases. The estimate is in the tradition of
Nair--Tenenbaum and Henriot \cite{nt,henriot}, but we prove the specific
determinant-one estimate used here. No uniform shifted-mean theorem is an
additional hypothesis.

\begin{theorem}[Affine mean]\label{thm:affine}
Let $1<c\le3$, let $U\ge4$ be an integer, and let
$F(v)=Av+B'$, $G(v)=Cv+D$ have nonnegative integer coefficients with
$AD-CB'=1$. Suppose that for every $0\le v<U$ the two values are positive
and $F(v)G(v)\le U^3$. Then
\begin{equation}\label{eq:affine}
 \sum_{0\le v<U} f_c(F(v))\tau_3(G(v))
 \ll_c U(1+\log U)^{c+1},
 \qquad f_c(n)=c^{\omega(n)}\frac{n}{\varphi(n)}.
\end{equation}
The implied constant does not depend on $A,B',C,D$ or $U$.
\end{theorem}

\subsection{Positive divisor increments and the Euler bound}

Write $f=f_c$ and $g=\tau_3$. Their values at $p^j$ for $j\ge1$
are $f(p^j)=cp/(p-1)$ and $g(p^j)=\binom{j+2}{2}$; both functions are
multiplicative and equal one at $1$. They are also submultiplicative
without a coprimality restriction. For $f$ this follows because its
constant value on positive powers is at least one. For $g$, addition
maps the pairs of triples of nonnegative exponents of totals $i$ and
$j$ onto the triples of total $i+j$: given such a triple, allocate
$i$ units successively from its three entries, leaving $j$ units.
Hence $g(p^{i+j})\le g(p^i)g(p^j)$.

For $w\in\{f,g\}$ and $0\le r\le1/4$ define a multiplicative function
$\Delta_{w,r}$ by
\[
 \Delta_{w,r}(1)=1,\qquad
 \Delta_{w,r}(p^j)=p^{jr}w(p^j)-p^{(j-1)r}w(p^{j-1})
 \quad (j\ge1).
\]
The local values before taking the difference are nondecreasing. All
increments are therefore nonnegative, and telescoping gives
\begin{equation}\label{eq:rankin-increment}
 w(n)n^r=\sum_{d\mid n}\Delta_{w,r}(d).
\end{equation}
For $1\le z\le U$ define
\[
 {\cal M}_{r,z}(u,v)=
 \sum_{\substack{d\mid u,\ e\mid v,\ de\le U\\
                  p\mid de\Rightarrow p\le z}}
       \Delta_{f,r}(d)\Delta_{g,r}(e).
\]
If $d_0\mid u$, $e_0\mid v$, $d_0e_0\le U$, and every prime dividing
$d_0e_0$ is at most $z$, the rectangle of divisor pairs of
$(d_0,e_0)$ is included. Hence \eqref{eq:rankin-increment} gives
\begin{equation}\label{eq:rectangle}
 {\cal M}_{r,z}(u,v)\ge f(d_0)g(e_0)(d_0e_0)^r.
\end{equation}

\begin{lemma}[Uniform harmonic mass]\label{lem:affine-mass}
For $0\le r\le1/4$, $1\le z\le U$, and $r\log z\le100$,
\[
 \sum_{\substack{de\le U\\p\mid de\Rightarrow p\le z}}
 \frac{\Delta_{f,r}(d)\Delta_{g,r}(e)}{de}
 \ll_c (1+\log U)^{c+1}.
\]
\end{lemma}
\begin{proof}
By nonnegativity we may remove $de\le U$, giving an upper bound
\[
 \prod_{p\le z}\ \prod_{w\in\{f,g\}}
       \sum_{j\ge0}\frac{\Delta_{w,r}(p^j)}{p^j}.
\]
For either function the $j\ge2$ terms sum to $O(p^{-3/2})$ uniformly
in $r$: the summands are bounded by $6(j+2)^2(p^{r-1})^j$,
$p^{r-1}\le2^{-3/4}$, and $(p^{r-1})^2\le p^{-3/2}$.
The $j=1$ term is $(w(p)-1)/p+w(p)(p^r-1)/p$.
Because $p\le z$, the inequality $e^v-1\le e^{100}v$
for $0\le v\le100$ bounds the second part by $O(r\log p/p)$.
For the first parts, $f(p)-1=c-1+O(1/p)$ and $g(p)-1=2$.
Multiplication gives a local factor at most
\[
 1+\frac{c+1}{p}+
 O\!\left(\frac{r\log p}{p}+p^{-3/2}\right).
\]
The cross-products of the nonconstant terms are $O(p^{-2})$,
since $p^r\le e^{100}$ on this range. Now
$\sum_{p\le z}\log p/p\ll1+\log z$ by the Chebyshev bound and partial
summation, and the $p^{-3/2}$ series converges. The errors contribute
only a bounded multiplicative factor, because $r\log z\le100$.
Using $1+x\le e^x$ and the Mertens product bound
$\prod_{p\le z}(1-p^{-1})^{-1}\ll1+\log z$ proves the estimate.
If $z<2$ the product is empty.
\end{proof}

\subsection{A common family of majorants for all summands}

The main step is to find small divisors $d_0,e_0$ for which
\eqref{eq:rectangle}, with a suitable tilt, absorbs the factors
outside the divisor pair. The available tilts must form one common
family: a separate Euler product for every value of $v$ would not
give the required mean bound.

First, for any fixed $\sigma>0$ there is $C_\sigma$ with
$f(n),g(n)\le C_\sigma n^\sigma$. By submultiplicativity and
$f(p)\le6$, $g(p)=3$, the local values at $p^j$ are at most $6^j$.
For $p\ge6^{1/\sigma}$ we already have $6^j\le p^{j\sigma}$;
for each of the finitely many smaller primes
$w(p^j)p^{-j\sigma}$ is bounded, since the numerator is polynomial
in $j$. Multiplying the finitely many suprema gives the assertion.

For a pair $u,v$ with $uv\le U^3$ sort the prime factors of $uv$ in
nondecreasing order, with multiplicity, tagging each by its operand.
Put $Y=U^{1/4}$ and take the longest prefix whose product is at most
$Y$. If the list ends there, or if the next prime is greater than
$Y$, keep this prefix. Otherwise include the next prime $p$, the
one that first takes the product above $Y$. Let $d_0,e_0$ be the
tagged products in the chosen prefix and $u_1,v_1$ the products of
the remaining factors with each tag. In particular,
\[
 u=d_0u_1,\qquad v=e_0v_1,\qquad
 f(u)g(v)\le f(d_0)g(e_0)f(u_1)g(v_1).
\]
There are three cases.

\paragraph{No remaining factor, or all remaining primes are greater than $Y$.}
The product outside the prefix is at most $U^3=Y^{12}$, so it has
at most twelve prime factors counted with multiplicity.
Submultiplicativity gives $f(u_1)g(v_1)\le6^{12}$.
Here $d_0e_0\le Y\le U$ and all prefix primes are at most $U$.
Thus \eqref{eq:rectangle} with $(r,z)=(0,U)$ majorizes the original
weight after multiplication by $6^{12}$.

\paragraph{The crossing prime satisfies $p\le e^{400}$.}
We are in the case $p\le Y$, and
$Y<d_0e_0\le Yp\le U^{1/2}$. All prefix primes are at most
$z=\min(U,e^{400})$, by the ordering of the list.
Take $r=1/4$, so $r\log z\le100$.
The subpower bound with $\sigma=1/100$ gives
\[
 f(u_1)g(v_1)\le C_{1/100}^2 U^{3/100}
 \le C_{1/100}^2(d_0e_0)^{1/4},
\]
since $3/100<1/16$ and $d_0e_0>U^{1/4}$. The last power is
precisely the one supplied by \eqref{eq:rectangle} with this tilt.

\paragraph{The crossing prime satisfies $e^{400}<p\le Y$.}
Set
\[
 i=\left\lfloor\frac{\log U}{\log p}\right\rfloor,\qquad
 r_i=\frac{100i}{\log U},\qquad z_i=\exp\!\left(\frac{\log U}{i}\right).
\]
Then $i\ge4$, $p\le z_i\le U$, $r_i\log z_i=100$, and
$r_i\le100/\log p<1/4$. As before $Y<d_0e_0\le U^{1/2}$,
and the prefix primes are at most $z_i$. The remaining primes
are at least $p$. Their number is thus at most
$3\log U/\log p<3(i+1)\le6i$. Consequently
\[
 f(u_1)g(v_1)\le6^{6i}\le e^{18i}
   \le e^{-i}(d_0e_0)^{r_i}.
\]
Here $(d_0e_0)^{r_i}>U^{r_i/4}=e^{25i}$.
Thus $e^{-i}{\cal M}_{r_i,z_i}(u,v)$ majorizes the weight.

In each case, the pair belongs to at least one of the specified
majorants multiplied by its scale. By nonnegativity, their
\emph{sum} is a pointwise majorant for every pair. The family
consists of the two fixed choices and the choices indexed by
$i\ge4$ with $r_i\le1/4$, which form a finite list for fixed $U$.
The sum of the scales is at most
$6^{12}+C_{1/100}^2+\sum_{i\ge4}e^{-i}$, independent of $U$.
This is why the cover does not add another factor $\log U$.

\subsection{Incidence and proof of the affine mean}

The determinant identity $A G(v)-C F(v)=1$ implies
$\gcd(F(v),G(v))=1$. For fixed $d,e$, a hit
$d\mid F(v)$, $e\mid G(v)$ requires $(d,e)=1$. It also forces
$(A,d)=(C,e)=1$: a prime dividing $A$ and $d$ would divide
both terms of the determinant identity, and the same argument
applies to $C,e$. Thus the two divisibility conditions each
prescribe one residue of $v$ modulo their divisor. They combine
by CRT to one residue modulo $de$. This argument includes the
trivial condition modulo $1$.

For $de\le U$, the number of hits in $[0,U)$ is at most
$U/(de)+1\le2U/(de)$. Interchanging finite sums gives
\[
 \sum_{0\le v<U}{\cal M}_{r,z}(F(v),G(v))
 \le 2U\sum_{\substack{de\le U\\p\mid de\Rightarrow p\le z}}
       \frac{\Delta_{f,r}(d)\Delta_{g,r}(e)}{de}.
\]
Apply Lemma~\ref{lem:affine-mass} to each majorant in the common
family. Its hypotheses hold in all three cases. Summing over
the bounded scales proves Theorem~\ref{thm:affine}.

\subsection{Application to a regular shell}\label{sec:affine-shell}

Consider a shell $V<R\le2V$ with $R>840$. Fix the small part $s_R=s$,
and let $q$ be a specified prime factor of $r_R$, or set $q=1$
for the total-load estimate. Write $h=sq$. Even $h$ cannot
contribute, since the original witness family is empty unless
$R\equiv3\pmod4$. If $h$ is odd, there is exactly one
$j\in\{1,3\}$ with $hj\equiv3\pmod4$. The contributing moduli
are therefore of the form
\[
 R=h(4v+j),\qquad (R+1)/4=hv+b,\qquad b=(hj+1)/4.
\]
The two affine forms $4v+j$ and $hv+b$ have determinant
$4b-hj=1$.

Assume $4h^2\le V$ and take $U=\lfloor 2V/h\rfloor+1$.
Every contributing $v$ is in $[0,U)$. Since $1\le j\le3$
and $1\le b\le h$, the values on this entire interval satisfy
$4v+j\le4U$ and $hv+b\le hU$. Also $U\ge4h$, so their product
is at most $4hU^2\le U^3$. Theorem~\ref{thm:affine} therefore
applies to the whole interval. Its nonnegative sum bounds the
sum over any subset of the shell.

Put $n=4v+j$, so $r_R=qn$. By submultiplicativity,
\[
 a(qn)=\frac{f_c(qn)}{qn}
 \le\frac{f_c(q)}q\frac{f_c(n)}n
 \ll_c\frac1q\frac{f_c(n)}n .
\]
For prime $q$ the extracted factor $f_c(q)/q$ is $c/(q-1)$,
including when $q\mid n$. For $q=1$ it is $1$.
Since $|W_R|\le\tau_3(hv+b)$ and $1/n<h/V$ in the shell,
Theorem~\ref{thm:affine} bounds the envelope sum by
\[
 \sum_{\substack{R\text{ in the shell}\\s_R=s,\ q\mid r_R}} b_R
 \ll_c\frac{hU}{qV}(1+\log U)^{c+1}
 \ll_c\frac{(1+\log V)^{c+1}}q .
\]
Only $R>840$ are included here. The last step uses
$hU\le2V+h\le3V$ and $U\le2V+1$.
For a subset $I_q^{\mathrm{reg}}\subseteq I_q$ with $R>840$ and
$8(s_Rq)^2\le R$, each shell containing a contributing modulus
satisfies $4(sq)^2\le V$, because $R\le2V$.
Sum over the $O(L)$ shells up to $B$ to obtain
\begin{equation}\label{eq:regular}
 \sum_{R\in I_q^{\mathrm{reg}}:s_R=s} b_R
 \ll_c L^{c+2}/q
 \qquad\text{uniformly in }s.
\end{equation}

\section{Choosing the parameters and summing the moments}\label{sec:params}

Fix \(0<\eps\le1\) and set \(c=1+\eps/4\), \(a=3+\eps/2\), and
\(y=\lceil L^a\rceil\). Take an integer \(k>48/\eps+4\).
Use a short-modulus cutoff \(T=\lceil\exp(L^\rho)\rceil\),
a small-part cutoff \(S=\exp(L^\rho/10)\), a tilt \(u=L^{-\rho/2}\),
and a free-prime cutoff \(Q=L^{D_0+2}\). For the explicit choice in the formal proof, take \(J\ge k+1\)
dominating the finite Euler-product exponents used in the harmonic
bounds (orders at most \(10(k+5)\)), and set
\(D_0=10(J+1)^2\), \(\rho=\eps/(100D_0)\).
For large \(B\), one has \(T\ge840\), \(u\log y\le1\), and
\(8(SQ)^2\le T\). In particular every dyadic shell contributing to
\(R>T,\ s_R\le S,\ q\le Q\) satisfies the geometry used in
\eqref{eq:regular}.

For \(q>Q\) use \eqref{eq:crude} on all of \(I_q\). For \(q\le Q\),
split \(I_q\) into short (\(R\le T\)), exceptional (\(s_R>S\)), and
regular moduli (the remainder). Apply \eqref{eq:crude} to the first
two parts, and \eqref{eq:regular} to the last. For each \(q\le Q\),
this cover may overlap: the upper bound is \(4^j\) times the sum of the
three moments (allowing a fourth, empty piece). The large primes are
summed separately. The individual estimates are:
\[
\begin{array}{c|c}
 \text{part} & \text{upper bound for }{\cal D}_j\\ \hline
 \text{crude, }q>Q & L^{D_0}/q^{j-1}\\
 \text{short} & L/q^{j-1}\\
 \text{exceptional} & L^{-D_0}/q^{j-1}\\
 \text{regular} & L^{j(c+2)+\eps/4}/q^j .
\end{array}
\]
The four estimates above follow as follows. For large $q$,
use $V\ll L^C/q$ in \eqref{eq:crude} and take $\ell=1$ in
\eqref{eq:coarse} to bound $J_j$. The Euler factor
$F_{j-1}(y)$ costs a fixed power of $1+\log y$, so a fixed
$D_0$ suffices. For the short set, the bounds on $V$ and
$J_j$ instead involve powers of $1+\log T=O(L^\rho)$. Take
$\rho$ small enough that these powers cost at most $L^{1/2}$
for every $j\le k$; the factor from $F_{j-1}(y)$ is a fixed
power of $1+\log L$ and is $O(L^{1/2})$.

On the exceptional set retain the crude bound for $V$. For
$J_j$ use Cauchy--Schwarz with the bound for $\ell=2$ in
\eqref{eq:coarse} and the harmonic mass bound of the exceptional
set. This adds the factor $S^{-u/2}=\exp(-L^{\rho/2}/20)$
to a fixed power of $L$, giving $L^{-D_0}$ for all sufficiently
large $B$. On the regular set, use the envelope version of
the moment bound with a constant times $L^{c+2}/q$ from
\eqref{eq:regular}. Raising it to the $j$th power preserves
$q^{-j}$, and the remaining factor $F_j(y)$ is
$O(L^{\eps/4})$.

Summing the \(k\)-th moments uses only
\(\sum_{q\ge z}q^{-m}\ll z^{-(m-2)}\) for \(m\ge2\), by comparison
with the convergent sum of reciprocal squares over positive integers.
The resulting upper bounds, apart from fixed constants, are
\[
 \frac{L^{D_0}}{Q^{k-3}},\qquad
 \frac{L}{y^{k-3}},\qquad
 \frac{L^{-D_0}}{y^{k-3}},\qquad
 \frac{L^{k(c+2)+\eps/4}}{y^{k-2}} .
\]
In the first term the exponent is
$D_0-(k-3)(D_0+2)\le-2$ since $k\ge4$. In the second and
third terms it is at most $1-a<-2$ and $-D_0-a<-2$, respectively.
The last exponent is $-k\eps/4+2a+\eps/4<-2$ by the choice of $k$.
Thus the total is $O(L^{-2})$, and multiplying by the constant
$\lambda^{-k}$ still gives a bound tending to zero. The dummy \(q=1\), with \(j=1\), gives
\({\cal D}_1(I_1)=O(L^{3+\eps})\), because the regular exponent is
\(c+2+\eps/4=3+\eps/2\). Thus \eqref{eq:momentbudget} follows from
\eqref{eq:moment} with \(H=\max(1,4{\cal D}_1(I_1))\) for large \(B\).
The finitely many remaining \(B\ge840\) are covered by fixing all
coordinates and increasing the common budget constant. Each fixed
prime power is at most \(B\), so
\begin{equation}\label{eq:cost}
 H=O(L^{3+\eps}),\qquad
 \log M\le y\log B=O(L^{4+\eps}).
\end{equation}

\section{Transfer to primes}

We use the finite-alphabet pointwise approximation lemma of
\cite[Weighted pointwise minorant]{weighted}. Its precise input is a
DNF \(g\) with \(m\) terms on independent uniform finite coordinates.
Give each coordinate a nonnegative cost; suppose that each cost
and the sum of costs in each term are at most \(W>0\).
For \(0<\xi\le1\) the lemma gives a real function \(P\le1-g\) with
\[
 \E((1-g)-P)\le\xi,\qquad
 D=O\!\left(W(1+\log(m+2)+\log(1/\xi))\right).
\]
Here \(P\) is a sum of functions each depending only on a set of
coordinates of total cost at most \(D\). The estimate is pointwise,
not just an \(L^2\) approximation. We now verify these inputs
and pass explicitly from coordinate cost to character conductor.

On a free \(q\)-power unit group, read the digits from least to
most significant. The first digit is uniform on \(\{1,\dots,q-1\}\);
each remaining digit is independently uniform on \(\{0,\dots,q-1\}\).
Group successive digits into blocks with right endpoints
\(1,2,4,8,\dots\), truncating the last endpoint at the available
exponent. A block ending at digit \(h\) costs \(h\log q\) and
depends only on reduction modulo \(q^h\).
A class modulo \(q^e\) prescribes a prefix of \(e\) digits. Test the
blocks meeting that prefix, testing only the relevant part of the
last block. Their endpoints sum to at most \(4e\): the next
untruncated endpoint is at most \(2e\), and the preceding geometric
sum together with it is less than twice that endpoint.
Consequently a forbidden class modulo \(R\), if compatible with
the fixed class, gives one term of cost at most \(4\log R\).
There are at most \(\sum_{R\le B}R\le B^2\) possibilities.
The union of these terms is exactly the bad set, so \(1-g=F\).

Apply the lemma with \(W=4L\) and \(\xi=e^{-10H}\).
We obtain \(D=O(L(L+H))\) and
\(\E P\ge \E F-e^{-10H}\ge e^{-4H}-e^{-10H}\).
A summand in \(P\) depending on a set of blocks depends only on
reduction modulo the product of the prime powers determined by
the largest used endpoint at each prime. Its logarithm is at
most the sum of the block costs, hence at most \(D\).
Such a summand has Fourier coefficients only on characters
factoring through that modulus: averaging along its reduction
fibers annihilates the characters nontrivial on the kernel.
Therefore the whole function \(P\) is supported on characters
of conductor at most \(e^D\).

There are at most \(\sum_{d\le e^D}\varphi(d)\le e^{2D}\)
such characters, by counting the primitive characters of each
conductor. Also \(0\le F\le1\), \(P\le F\), and
\(\E(F-P)\le e^{-10H}\), so
\(\E|P|\le\E F+\E(F-P)\le2\).
Each Fourier coefficient is at most this last quantity in
absolute value. Thus the sum of absolute coefficients is at most
\(2e^{2D}\). The pointwise inequality permits a comparison against
nonnegative prime weights.

Dirichlet GRH gives the smoothed progression estimate at each actual
modulus \(M\cond(\chi)\), through the explicit-formula development in
\cite{bs,formal}. The normalized total error is bounded by
\[
 O\!\left(e^{2D}Me^{D}X^{-1/2}
          \log^2(2XMe^{D})\right).
\]
Here is the normalization and the error calculation in detail.
Use the earlier paper's nonnegative tent-smoothed prime weights
$w_X(p)$ supported on $(X/2,X]$, with $w_X(p)\le\log X$.
Write $Y_0=4\lfloor X/4\rfloor$. The progression estimate
used in the weighted transfer is, for every reduced class $b\bmod D$,
\[
 \sum_{p\equiv b\ (D)}w_X(p)
 =\frac{Y_0}{16\varphi(D)}
   +O\!\left(\sqrt X\log^2(2XD)\right).
\]
The tent of height $Y_0/4$ and base $Y_0/2$ has area $Y_0^2/16$;
division by $Y_0$ in the prime weight gives the displayed main term.
The rounding only removes a bounded number of integers near the
support edges, and those terms are covered by the error.
This is the GRH input from the companion transfer and its
explicit-formula development \cite{weighted,bs,formal}.

Let $N=\mathcal M/M$, so $(M,N)=1$. A character of the free unit
group with conductor $d$ depends only on the class modulo $d\mid N$.
Primes under consideration exceed $B$ for large $X$, hence are units
modulo all these moduli. For each unit class $b\bmod d$, combining
$p\equiv b\bmod d$ with $p\equiv z\bmod M$ gives a single reduced class
modulo $Md$. Sum the progression estimate over $b$ against the
character values, whose absolute values are at most one, and multiply
by $16\varphi(M)/Y_0$. For the main term,
$\varphi(Md)=\varphi(M)\varphi(d)$, so the result is exactly the
uniform mean of that character on the unit group modulo $d$.
This is also its mean on the free group modulo $N$, because
reduction of units has fibers of equal size.
The normalized error is
\[
 \ll \varphi(M)\varphi(d) X^{-1/2}\log^2(2XMd)
 \le Md\,X^{-1/2}\log^2(2XMd).
\]
Summing this inequality against the absolute Fourier coefficients
of $P$ gives the displayed error above, since
$d\le e^{D}$ and their sum is at most $2e^{2D}$.
In particular, the argument never needs equidistribution modulo
the full free modulus $N$.

For \(B=B_\alpha(X)\), choose \(0<\eps\le1\) with
\((4+\eps)\alpha<1\). By \eqref{eq:cost},
\(D+\log M=O((\log X)^{(4+\eps)\alpha})=o(\log X)\);
the error is \(X^{-1/2+o(1)}=o(e^{-4H})\).
Undo the normalization by the main term of size
\(\asymp X/\varphi(M)\), and divide by the maximum prime weight,
at most \(\log X\). This gives \(\gg Xe^{-4H}/(\varphi(M)\log X)\)
avoiding primes. They are \(1\bmod840\) by the choice of \(z\).
Using \(\varphi(M)\le M\) and \eqref{eq:cost} proves
Theorem~\ref{thm:main}.

\section{Formal verification and cited inputs}

The proof above spells out the affine estimate and the arithmetic
step it supplies. The standard prime estimates, the local lemma,
and the earlier weighted Fourier minorant are cited inputs.
The Lean development independently checks the formal implication
from Dirichlet GRH.

The \href{\repository/tree/main/lean/quarter-range}{Lean source and replay
instructions} accompany this paper. The final declaration is
\begin{quote}\small
\nolinkurl{PrimeAvoidanceV11.es_counting_one_quarter_mod840}.
\end{quote}
The deterministic moment bounds and the finite CRT realization are
proved separately before they are composed with the prior weighted
conductor transfer. In particular, neither the moments nor a shifted
density estimate are additional hypotheses of the endpoint.
The pinned Lean 4.36.0 build and nine-declaration \texttt{\#print axioms}
audit report only \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}, with no \texttt{sorryAx} dependency. Dirichlet GRH
appears as an explicit hypothesis. The Lean result checks the
divisibility predicate \eqref{eq:witness}; the link with the
unit-fraction equation uses the cited criterion rather than a
separate Lean formalization of that equivalence.

\paragraph{Disclosure.} Prepared with ChatGPT. This preprint has not been peer reviewed.

\end{document}